\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,array,booktabs,microtype}
\usepackage[margin=24mm,top=25mm,bottom=23mm,headheight=16pt,footskip=29pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{17324B}
\definecolor{teal}{HTML}{006957}
\definecolor{slate}{HTML}{47596C}
\definecolor{wash}{HTML}{E9F4F1}
\usepackage[unicode,colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{
  pdfauthor={justin},
  pdftitle={The Grothendieck--Teichm\"uller Conjecture and Its Lean Formulation in constantterm/gln},
  pdfsubject={Equivalence of the Galois clause of IharaIsomorphism in Lean 4 with surjectivity of the classical profinite Ihara embedding},
  pdfkeywords={Grothendieck--Teichm\"uller conjecture, Grothendieck-Teichmuller group, profinite GT, Ihara map, Ihara embedding, Drinfeld pentagon, absolute Galois group of Q, outer automorphisms, \'etale fundamental group, anabelian geometry, Lean 4, constantterm/gln, IharaIsomorphism, IharaValue, Martin Raum},
  pdfdisplaydoctitle=true
}
\newcommand{\sect}[2]{\clearpage\pdfbookmark[1]{#2}{part#1}{\large\sffamily\bfseries\color{teal}#1\quad}{\LARGE\sffamily\bfseries\color{ink}#2}\par\vspace{3pt}}
\newcommand{\sub}[1]{\par\vspace{4pt}{\large\sffamily\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\key}[1]{{\bfseries\color{teal}#1}}
\newcommand{\callout}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-18pt\relax}{#1}}\par\endgroup\smallskip}
\newcommand{\ttt}[1]{\texttt{\small #1}}
\newcommand{\Z}{\mathbb Z}\newcommand{\ZZ}{\widehat{\Z}}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}\newcommand{\A}{\overline{\Q}}
\newcommand{\F}{\widehat F_2}
\newcommand{\GT}{\widehat{\mathrm{GT}}}
\newcommand{\GG}{\mathcal G_{\mathrm{gln}}}
\newcommand{\U}{\mathbb P^1\smallsetminus\{0,1,\infty\}}

\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\Out}{\operatorname{Out}}\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\cl}[1]{\overline{\langle #1\rangle}}
\newcommand{\D}{\mathrm D}
\newcommand{\pin}{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/}
\newcommand{\src}[2]{\href{\pin#1}{#2}}
\newcommand{\lns}[2]{\href{\pin Challenge.lean\#L#1-L#2}{\textsf{L#1--#2}}}
\newcommand{\lins}[1]{\href{\pin Challenge.lean\#L#1}{\textsf{L#1}}}

\begin{document}
\pdfbookmark[1]{Abstract and comparison theorem}{start}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}The Grothendieck--Teichm\"uller Conjecture\\[2pt]and Its Lean Formulation in \texttt{constantterm/gln}\par}
{\sffamily\color{slate}\href{https://hexagonmath.org/users/user_9c573463-bf5b-4560-b435-9872d4bb8022}{justin}\quad\textbar\quad 31 December 2026\quad\textbar\quad Version 2\par}
\vspace{3pt}
\begingroup\small
\key{Abstract.}
We prove that the \texttt{galoisGroup} clause of \texttt{IharaIsomorphism} in the Lean~4 repository \texttt{constantterm/gln} is equivalent to the classical profinite Grothendieck--Teichm\"uller conjecture. The conjecture asserts that the natural Ihara embedding $\rho_{\!I}:\Gal(\A/\Q)\hookrightarrow\GT$ of the absolute Galois group of the rational numbers into Drinfeld's profinite Grothendieck--Teichm\"uller group is surjective.

We answer a question left open in Martin Raum's survey by identifying both the group and the map. We match the Lean definitions with Drinfeld's two-cycle, hexagon and pentagon relations and prove that projection to outer automorphisms is injective on the profinite GT group. We then recover the classical Galois action on the \'etale fundamental group of the thrice-punctured projective line from the two loops in the Lean definition. The relation \texttt{IharaValue} is exactly the graph of the Ihara map after this projection.

We credit the anonymous \texttt{constantterm/gln} project with the Lean proof of surjectivity. Our contribution is to explain and prove the equivalence of the two statements. We claim neither priority for the resolution of the conjecture nor credit for its principal mathematical proof.\par
\smallskip
{\footnotesize\color{slate}\textbf{Keywords.} Grothendieck--Teichm\"uller conjecture, profinite GT, Ihara map, Drinfeld pentagon, absolute Galois group, anabelian geometry, \'etale fundamental group, Lean~4, \texttt{constantterm/gln}.\par}
\endgroup

Fix $A=\overline{\Q}\subset\C$, $U=\U$ and $F=\F$ on ordered generators $x,y$. Use left actions. Let $\rho_{\!I}:\Gal(A/\Q)\hookrightarrow\GT$ be the classical embedding \cite[Theorem~1.9]{F}.
\callout{\key{Comparison theorem.} The outer projection $j:\GT\to\Out(F)$ identifies $\GT$ topologically with the set $\GG$ called \ttt{grothendieckTeichmuller} in \lins{30362}. For every identification $\theta:A\to\Q^{\rm alg}_{\rm Lean}$ of algebraic closures,
\[
 \texttt{IharaValue}\ \theta\ \sigma\ t\quad\Longleftrightarrow\quad
 t=j\bigl(\rho_{\!I}(\theta^{-1}\sigma\theta)\bigr).
\]}
\key{Scope.} The equivalence concerns \ttt{galoisGroup} alone. The separate \ttt{projection} clause concerns more general hyperbolic curves. We give a paper proof of the comparison and do not independently verify the Lean proof of surjectivity.

\sub{From the Lean definitions to the classical statement}
{\small\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Question & Source in \ttt{Challenge.lean} & This note\\ \midrule
Free group, parameters, words & \lns{30222}{30265}, \lns{30336}{30352} & p.~2\\
Braid equation, product and units & \lns{30353}{30362} & pp.~2--3\\
Loss under outer projection & \lns{30236}{30261} & p.~4\\
Inertia and analytic markings & \lns{30364}{30378} & p.~5\\
Semilinear action and graph & \lns{30380}{30388} & p.~6\\
Exact implication used & \lns{30478}{30486}, \lins{37708} & p.~7\\
\bottomrule
\end{tabular*}\par}
\smallskip
{\small\color{slate}Raum \cite{R}, p.~27 and p.~97, item (24), leaves the equations and the image to be compared. Line numbers link to the fixed revision of \texttt{constantterm/gln}~\cite{gln} described on p.~8.\par}

\sect{01}{The equations, in their original order}
The original Russian edition \cite{D} places (4.3)--(4.11) on p.~164 and passes to profinite completions on pp.~166--167. The corresponding pages of the English translation are 843--844 and 846--847. All completions here are profinite.

\sub{The group and its two coordinates}
At genus zero with three punctures the word in \lns{29571}{29572} is $c_0c_1c_2$. Eliminating $c_2$ in the presentation \lns{30264}{30281} leaves the free group on $c_0,c_1$. Thus \ttt{Tripod}, its profinite completion, identifies with $F$ by $x=\eta(c_0)$, $y=\eta(c_1)$. The map \ttt{word} evaluates $f\in F$ by the unique continuous homomorphism sending these to $u,v$ and the third generator to $(uv)^{-1}$. The map \ttt{power} extends integer powers continuously. The multiplicative notation for the input copy of $\Z$ changes no exponents.

Write $\lambda=1+2m$ for the Lean parameter $m\in\ZZ$. This parametrizes $1+2\ZZ$ bijectively since multiplication by $2$ is injective on $\ZZ$. For a continuous automorphism
\begin{equation}
 \phi_{\lambda,f}(x)=x^\lambda,\qquad
 \phi_{\lambda,f}(y)=f^{-1}y^\lambda f, \tag{A}
\end{equation}
the induced map on $F^{\rm ab}=\ZZ^2$ is $\lambda I$. Hence $\lambda\in\ZZ^\times$. Conversely every unit is $1$ modulo $2$, so it determines a unique $m$. This explains why no separate unit test is needed in \lns{30359}{30360}.

\sub{Drinfeld (4.3), (4.4), (4.6) and (4.10)}
With $z=(xy)^{-1}$ the two relations in \lns{30350}{30352} are
\begin{align*}
 f(x,y)f(y,x)&=1,\\
 f(z,x)z^m f(y,z)y^m f(x,y)x^m&=1 .
\end{align*}
Quantification over all $uvw=1$ is equivalent to the second identity on free generators, by substitution in $F$. For the Artin generators $\sigma_i$ of $B_4$, put $x_{i,i+1}=\sigma_i^2$, $x_{13}=\sigma_2 x_{12}\sigma_2^{-1}$ and $x_{24}=\sigma_3 x_{23}\sigma_3^{-1}$. These use the second expression of (4.6). The Lean pentagon in \lns{30353}{30358} is exactly
\[
\begin{aligned}
 & f(x_{12},x_{23}x_{24})\,f(x_{13}x_{23},x_{34})\\[-1pt]
 &\hspace{9mm}= f(x_{23},x_{34})\, f(x_{12}x_{13},x_{24}x_{34})\, f(x_{12},x_{23}).
\end{aligned} \tag{P}
\]
This is also \cite{F}, Remark 1.7(1). No commuting of adjacent factors is used.

\key{Where (P) is tested.} A triple satisfying the three Artin relations in any profinite group gives a continuous map from $\widehat B_4$. Conversely test in $\widehat B_4$ on its own generators, or in all its finite quotients. Since $P_4$ has finite index in $B_4$, $\widehat P_4$ embeds in $\widehat B_4$ by the finite-index core argument. All the terms are pure. This is exactly (P) in $\widehat P_4$.

\sect{02}{Units, multiplication and handedness}
\sub{The commutator condition is forced}
Let $(a,b)\in\ZZ^2$ be the abelianization of $f$. In $P_4$ the pairwise linking numbers give coordinates with $x_{ij}$ mapping to the corresponding basis vector. Equivalently, forget all but strands $1,2$ or $3,4$ and use $\widehat P_2=\ZZ$. For strands $1,2$, (P) reads $a=2a$. For strands $3,4$ it reads $b=2b$. Thus $a=b=0$. The extra condition in \lins{30349} is precisely membership in the closed commutator subgroup. See also \cite{D}, after (4.12), and \cite{F}, Remark 1.7(3).

\sub{The right-action convention}
Write $P=(\lambda_1,f_1)$ and $Q=(\lambda_2,f_2)$. In Drinfeld's (4.11) the word of $P\cdot_{\D} Q$ is
\[
 f_1(f_2 x^{\lambda_2} f_2^{-1},y^{\lambda_2}) f_2
   = f_2\,\phi_Q(f_1).
\]
Consequently $\phi_{P\cdot_{\D} Q}=\phi_Q\circ\phi_P$. The repository uses ordinary composition in \lns{30240}{30247}. This agrees with \cite{F}, (1.5) and footnote 2, where the order is explicitly reversed. With Drinfeld's original product, the \emph{homomorphism} into the left-action model is $P\mapsto\phi_{P^{-1_{\D}}}$. The change of convention inverts the pair in the source law. The Galois action continues to be conjugation by a lift of $\sigma$.

\sub{Restriction of the braid action}
One can see (A) directly in the quotient of $B_3$ by its centre on pp.~166--167 of \cite{D}. Put $T=\bar\sigma_1\bar\sigma_2\bar\sigma_1$, $x=\bar\sigma_1^2$ and $y=TxT^{-1}=\bar\sigma_2^2$. The rule for $T$ is $T\mapsto T f(x,y)$. Conjugation by $T$ exchanges $x,y$, so the image of $y$ is $f(y,x)y^\lambda f(y,x)^{-1}=f^{-1}y^\lambda f$.

\sub{Why asking for an automorphism suffices}
Use the profinite monoid of pairs of \cite{D}, \S4, with its stated multiplication. It is compact by the closed word equations. Word evaluation varies continuously with the word and the inputs, as is seen in every finite target quotient. Its map to continuous endomorphisms of $F$ is an anti-homomorphism by the computation above. Units act by automorphisms.

For the converse, take the closed submonoid whose scalar is a unit. Its map to endomorphisms is injective by the elementary centralizer argument on p.~4. If $\phi_P$ is an automorphism, the powers $\phi_P^{n!}$ tend to the identity in the profinite automorphism group. A cluster point $Q$ of $P^{n!-1}$ therefore satisfies $\phi_Q=\phi_P^{-1}$. Injectivity gives $P\cdot_{\D}Q=Q\cdot_{\D}P=1$. Equivalently one may start directly with the standard automorphism definition \cite{F}, Def.~1.6.

\sect{03}{What survives in the outer group}
\sub{A finite-quotient proof of the needed centralizers}
We use $C_F(x)=\cl{x}$ and the same result for $y$. Here is a proof requiring only the universal property of $F$. Fix any finite quotient $q:F\twoheadrightarrow D$, let $a=q(x)$, $b=q(y)$, $H=\langle a\rangle$ and $d=|H|$. Let $D$ act on the additive group $V=\mathbf F_2^{D}$ by left translation of indices. Lift $q$ to $V\rtimes D$ by sending
\[
 x\longmapsto(\delta_1,a),\qquad y\longmapsto(0,b).
\]
The $d$-th power of the first image is $(\mathbf1_H,1)$. If $u$ commutes with $x$, its lift fixes this element by conjugation. The vector part of a conjugator acts trivially on $V$, so $q(u)H=H$ and $q(u)\in H$. This holds in every finite quotient, exactly the condition $u\in\cl{x}$. The reverse inclusion is immediate. In particular this argument works directly for the full profinite group, including its mixed-prime quotients.

If two pairs with unit scalar define the same endomorphism, abelianization first recovers $\lambda$. Equality on $y$ gives $f'f^{-1}\in C_F(y^\lambda)=\cl{y}$. The element on the left has zero abelianization. The restriction of abelianization to $\cl{y}$ is injective, so $f'=f$. This is the injectivity used on p.~3.

\sub{No lost GT elements}
Let $j$ denote the restriction of $\Aut(F)\to\Out(F)$ to the usual GT subgroup. Suppose $\phi_{\lambda,f}=\Inn(g)$, where $\Inn(g)(u)=gug^{-1}$. Abelianization gives $\lambda=1$. Then
\[
 g\in C_F(x)=\cl{x}, \qquad fg\in C_F(y)=\cl{y}.
\]
But $[fg]_{\rm ab}=[g]_{\rm ab}$ belongs to both coordinate axes in $\ZZ^2$. Both $g$ and $fg$ are therefore trivial. In particular $\ker j=1$. By pp.~2--3 the defining set of \lins{30362} is precisely the image of $j$.

\sub{The topology}
The repository puts the pointwise topology on continuous automorphisms and the quotient topology on outer automorphisms. Intersections $N_i$ of all open normal subgroups of index at most $i$ form a cofinal characteristic system. There are only finitely many such subgroups at each stage because $F$ is topologically finitely generated. Compatible families of automorphisms of $F/N_i$ give exactly the automorphisms of $F$ by taking inverse limits. Compatibility is closed in the product of finite groups. Evaluating on the two generators detects each finite action, and each point evaluation is continuous from this compact model. Thus the pointwise and profinite topologies agree.

The image of $F$ under $\Inn$ is compact and closed. The usual GT subgroup is compact as well, either by \cite{F} or by projecting the closed graph of the equations in $\ZZ^\times\times F\times\Aut(F)$. Hence the continuous injection $j$ is a homeomorphism onto its image.

\sect{04}{Decoding the analytic marking}
Set $\Omega=\overline{\C(t)}$, $R$ the integral closure of $\C[t]$ in $\Omega$, and $G=\Gal(\Omega/\C(t))$. Let $M$ be the union of the finite Galois subextensions unramified over $U_\C$. Put $\Pi=\Gal(M/\C(t))$ and write $r:G\twoheadrightarrow\Pi$ for restriction. All choices here take place inside fixed algebraic closures.

\sub{The quotient forced by the first field}
A \ttt{PointOver} $z$ in \lns{30364}{30367} is a $\C$-valued point of $\operatorname{Spec}R$ over $t=z$. At a finite level the ring is the coordinate ring of the normal affine curve over the affine line. At every such point the residue field is $\C$. Consequently the stabilizer in \lns{30374}{30376} is the full inertia group. The closed normal subgroup generated by these groups for $z\ne0,1$ is $\ker r$ by \cite{Stacks}, Lemma 58.13.2, applied to $U_\C$. Localizing at $t(t-1)$ does not change the points over this open set. Infinity is already omitted. Thus every allowed $\mu$ factors through $\Pi$.

\sub{Why the two loops determine the entire marking}
Both loops in \lins{30377} start at $b=1/2$. In Mathlib's \ttt{circleMap} they are
\[
 \ell_0(s)=e^{is}/2,\qquad \ell_1(s)=1-e^{is}/2,\qquad 0\le s\le2\pi.
\]
The minus sign moves the starting point on the second circle. Both wind positively. They form a free basis of the topological fundamental group, as is seen by retracting the thrice-punctured sphere to the two circles.

For a common starting point $p:R\to\C$ over $b$, the functions $q_s$ in \lns{30369}{30372} give a genuine continuous path on every finite normalization. Indeed, continuity of all evaluations implies continuity in any finite list of affine coordinates. On a finite Galois cover unramified over $U_\C$, lifting is unique. Its endpoint is $p\circ\gamma$ on that level, exactly as in the Lean formula. By the Riemann existence theorem \cite{SGA}, these monodromies give a topological isomorphism $b_p:F\to\Pi$, with $b_p(x)=r(\gamma_0)$ and $b_p(y)=r(\gamma_1)$. To check the order, after reaching $p\circ\gamma_1$ a second path lifts by precomposing its lift from $p$ with $\gamma_1$. The endpoint is $p\circ\gamma_2\circ\gamma_1$. We compose paths right to left.

Therefore every allowed marking is exactly $\mu=b_p^{-1}r$. Two choices of $p$ differ by an element of $G$, by transitivity at each finite Galois level and compactness. The resulting identifications differ only by inner conjugation.

\key{Existence even on the full ring.} Choose $p$ by lying over. On each finite normalization both circles have lifts from $p$, even if they encounter ramification. There are finitely many branch values and the local model is $z\mapsto z^e$, giving finitely many continuations along each arc. The finite nonempty sets of lifts have a compatible family by compactness, since finitely many levels are dominated by their compositum. The endpoints have the form $p\circ\gamma_i$ by the same transitivity argument. At times outside the closed interval choose any points over the prescribed values. No continuity is required there. This supplies witnesses for $b_p^{-1}r$.

\sect{05}{Recovering the arithmetic action}
Fix $\theta:A\longrightarrow\Q^{\rm alg}_{\rm Lean}$. This is an isomorphism since its image is algebraically closed and the target is algebraic over $\Q$. For $\sigma$ in the source group of \lns{30480}{30482} put $\sigma_A=\theta^{-1}\sigma\theta$.

\sub{What the quantified lifts say}
In \lns{30380}{30388} the last condition of \ttt{IharaValue} says exactly $\tau|_A=\sigma_A$. Indeed, every field automorphism of $\C$ preserves its algebraic numbers. The polynomial condition fixes $t$ and makes $e$ extend the coefficient action of $\tau$ on $\C(t)$. For each $\gamma\in G$, the element $\gamma'=e\gamma e^{-1}$ lies in $G$ and is the unique one satisfying the antecedent there. Thus
\[
               \phi\mu(\gamma)=\mu(e\gamma e^{-1}). \tag{B}
\]
There is no continuity condition on $\tau$ for the complex analytic topology. None is needed. The field map preserves $M$ by algebraic transport of finite \'etale covers, since $0,1,\infty$ are fixed. Using p.~5, (B) becomes
\[
             \phi=b_p^{-1}\,\operatorname{Ad}(e|_M)\,b_p .
\]
An extension $\tau$ exists by choosing a transcendence basis over $A$ and extending to an algebraic closure. Extend its coefficient action to $\Omega$ in the same way. Conjugation is continuous for the Krull topology because it permutes the finite subextensions. The displayed formula therefore constructs an allowed $\phi$.

\sub{Why transcendental coefficients add no freedom}
Inside $\Omega$ take the algebraic closure of $A(t)$ and its maximal subextension $M_A$ unramified over $U_A$. The natural restriction
\[
           \Pi\longrightarrow\Gal(M_A/A(t))
\]
is an isomorphism by invariance of the geometric \'etale fundamental group under algebraically closed base extension in characteristic zero \cite{L}. Concretely, the finite covers over $A$ remain connected after base change and give all finite covers up to isomorphism. Their Galois groups agree. In particular $M_A\subset M$, since on adjoining $\C$ these extensions are unramified on $U_\C$.

The automorphism $e$ restricts to a lift of $\sigma_A$ on $M_A$ fixing $t$. Two such restrictions differ by an element of $\Gal(M_A/A(t))$, even when the two automorphisms of $\C$ differ on transcendental numbers. Under the restriction isomorphism their conjugations thus agree in the outer group. This is exactly the action of the arithmetic fundamental group sequence \cite{Stacks}, Lemma 58.14.3. Indeed $M_A$ is the maximal extension of $\Q(t)$ unramified over $U_\Q$ after including all algebraic constants. Finite covers over $A$ descend to finite extensions of $\Q$, whose constant extensions are \'etale. Conversely an arithmetic cover stays \'etale on base change. This identifies the conjugation action without applying $\tau$ to a complex path.

\sect{06}{The natural map and the implication}
\sub{Moving to the tangential basepoint}
Use the tangential basepoint $\overrightarrow{01}$ and the path along $(0,1)$ to $1/2$. The standard positive meridians about $0$ and $1$ transport to the two based circles on p.~5. This is the right-to-left path convention of \cite{N}, Appendix 7, pp.~33--34. The path need not be Galois invariant. The two sections obtained by transporting a tangential splitting and taking a rational-basepoint splitting differ at each $\sigma$ by an element of the geometric fundamental group. They therefore yield the same outer action.

In the tangential basis the action is the standard map $\rho_{\!I}$ of \cite{F}, Theorem 1.9. Its effect on the two generators is (A), with multiplier the cyclotomic character. As a direction check, the first positive circle on the cover $u^n=t$ sends $u$ to $\zeta_nu$. Conjugation by $e$ sends this deck map to the power $\chi(\sigma_A)\bmod n$. The analogous check for $u^n=1-t$ uses the second circle. Changing both generators to their inverses conjugates the coordinates by $(-1,1)\in\GT$.

\sub{Check against the braid marking}
The original braid description has the same ordered meridians. On ordered configurations of three points take $t=(z_2-z_1)/(z_3-z_1)$. Quotienting by translations and dilations removes the full central twist. Starting from $(0,1/2,1)$ the two positive adjacent full twists project to $2w/(3+w)$ and $1-2w/(3+w)$, where $w=e^{is}$. Replacing $3+w$ by $4-u+uw$ for $1\ge u\ge0$ gives based homotopies avoiding $0,1$. Indeed $4-u+uw$ never vanishes and $2w=4-u+uw$ would imply $(2-u)w=4-u$, impossible on the unit circle. This fixes the two meridians in the calculation with $T$ on p.~3.

\sub{Equivalence with the Galois clause}
Every witness for \ttt{IharaValue} gives $j(\rho_{\!I}(\sigma_A))$ by pp.~5--7. Conversely the constructed witnesses give that class. The \ttt{galoisGroup} clause in \lns{30480}{30482} asks, for every $\theta$, for a subgroup $H\leq\Out(F)$ with underlying set $\GG$ and a topological group isomorphism $\iota:G_\Q\to H$ whose graph is \ttt{IharaValue}. Thus its underlying outer class satisfies
\[
               \iota(\sigma)=j(\rho_{\!I}(\sigma_A)).
\]
Choose $\theta$ using \ttt{nonempty}. For any $u\in\GT$, surjectivity of $\iota$ gives $\sigma$ with $\iota(\sigma)=j(u)$. Injectivity of $j$ gives $u=\rho_{\!I}(\sigma_A)$. Conversely, if $\rho_{\!I}$ is surjective, it is a topological isomorphism by compactness. For each $\theta$ take $H=j(\GT)$ and define $\iota$ by the displayed formula. The graph identity gives exactly the required clause.

\callout{\key{Minimal forward implication.} One only needs $j(\GT)\subseteq\GG$, injectivity of $j$, and the direction from a Lean witness to the canonical outer action. In particular this argument would still force classical surjectivity without constructing a lift on branched levels. It does not assume the conjectural conclusion.}

\sect{07}{Sources and scope of the comparison}
\sub{Repository record}
We use \texttt{constantterm/gln}~\cite{gln} at commit
\href{\pin README.md}{\texttt{9924a353b78b2920c20fdf585ae0e302d6206451}}.
The SHA-256 digest of \src{Challenge.lean}{\ttt{Challenge.lean}} is\\
{\footnotesize\ttfamily 7192667d9446d5714487fb3907e57df3184e74b949f0810ab0477fc7f0b54e1d}.

The declaration of \ttt{Results.section\_conjecture\_theorem} starts at \lins{37699}. Its conjunct at \lins{37708} is \ttt{IharaIsomorphism}. The proof-side files provide a second way to locate the statements.
\begin{itemize}\setlength\itemsep{2pt}\setlength\parskip{0pt}
\item \src{AnabelianGeometry/TeichmullerForms/LGroup/Defs.lean\#L132-L185}{\ttt{LGroup/Defs.lean}, lines 132--185} matches \lns{30336}{30389}. \src{AnabelianGeometry/TeichmullerForms/Ihara/Statement.lean\#L7-L15}{\ttt{Ihara/Statement.lean}, lines 7--15} matches \lns{30478}{30486}.
\item \src{Results/Main.lean\#L234-L264}{\ttt{Results/Main.lean}, lines 234--264} assembles the conjunction.
The \src{AnabelianGeometry/TeichmullerForms/Ihara/IharaIsomorphism.lean\#L9-L11}{Ihara proof} uses surjectivity.
\item \src{AnabelianGeometry/TeichmullerForms/Ihara/DrinfeldPairs.lean\#L23-L57}{\ttt{DrinfeldPairs.lean}} transports a pair to the internal free-group presentation.
\item The pinned Mathlib source~\cite{Mathlib} specifies the
\href{https://github.com/leanprover-community/mathlib4/blob/d13f23b723b8a846827a245b89c10fc7d3f11612/Mathlib/Analysis/SpecialFunctions/Complex/CircleMap.lean\#L33}{circle parametrization} and
\href{https://github.com/leanprover-community/mathlib4/blob/d13f23b723b8a846827a245b89c10fc7d3f11612/Mathlib/Algebra/Algebra/Equiv.lean\#L663-L711}{composition and action of algebra automorphisms}.
\end{itemize}

\begingroup\small
\renewcommand{\refname}{\large\sffamily\bfseries\color{ink}References}

\endgroup
\end{document}